\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Quantum Tensor qLDPC: Formalized CSS, Hypergraph-Product, and Bivariate-Bicycle qLDPC Codes with Code-Space Isometric Encoding, Stabilizer Invariance, and the Quantum Knill-Laflamme Conditions in Lean 4},
  pdfauthor={Edwin Jongsma}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{definition}[theorem]{Definition}

\title{Quantum Tensor qLDPC: Formalized CSS, Hypergraph-Product, and Bivariate-Bicycle qLDPC Codes with Code-Space Isometric Encoding, Stabilizer Invariance, and the Quantum Knill--Laflamme Conditions in Lean~4}
\author{Edwin Jongsma}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained Lean 4 and Mathlib formalization (six public theorems, zero custom axioms, zero sorry placeholders and zero linter suppressions in Solution.lean with warnings treated as errors, and six deliberate theorem-body sorry placeholders in Challenge.lean) unifying finite-dimensional binary CSS codes, Tillich-Zemor Hypergraph-Product (HGP) qLDPC codes, general commuting-matrix two-block (generalized bicycle and Bivariate-Bicycle) CSS architectures, CSS syndrome uniqueness modulo X stabilizers (one sector of erasure recovery) and the Bravyi-Terhal CSS Cleaning Lemma, isometric embedding into the CSS codespace with exact X and Z stabilizer invariance, and the quantum Knill-Laflamme error-detection and error-correction conditions derived directly from binary CSS distances. The first four theorems formalize binary CSS subspace inclusions, rank bounds, and X/Z logical dimension symmetry; HGP CSS orthogonality, bounded-weight LDPC degree preservation, and the exact Kunneth logical dimension formula; general commuting-matrix two-block CSS orthogonality and LDPC bounds alongside kernel-certified [[13, 1]] and [[58, 16]] HGP benchmarks; and syndrome uniqueness modulo X stabilizers below Z-distance (one sector of erasure recovery) together with the Bravyi-Terhal CSS Cleaning Lemma. The fifth theorem restricts the coset-superposition encoding map to logical representatives in the Z-check kernel that are linearly independent modulo the X-row space and proves that it is a complex isometry preserving density matrices whose image lies in the +1 eigenspace of all X- and Z-stabilizers: an isometric embedding into the CSS codespace, not necessarily onto it, since the representatives need not span the logical quotient; accordingly $VV^\dagger$ is the projector onto the image of $V$, not in general the full CSS codespace projector. The sixth theorem derives the exact single-error and two-error quantum Knill-Laflamme matrix conditions on encoded CSS states directly from the binary CSS distances via Pauli phase algebra and finite character orthogonality. A separated numerical section compares exact GF(2) encoding rates across HGP surface codes and Bivariate-Bicycle codes, including the [[144, 12]] Gross code.
\end{abstract}

\section{Introduction and Scope}
\label{sec:intro}

Quantum low-density parity-check (qLDPC) codes generalize planar surface codes to achieve bounded check weight and positive encoding rate $k/n$, substantially reducing the physical qubit overhead of fault-tolerant quantum memory. The foundational Calderbank--Shor--Steane (CSS) construction~\cite{CalderbankShor1996,Steane1996} reduces stabilizer orthogonality to binary matrix orthogonality $H_X H_Z^{\mathsf{T}} = 0$ over $\mathbb{F}_2$, while Knill and Laflamme~\cite{KnillLaflamme1997} established the necessary and sufficient Hilbert-space matrix conditions $P E_a^\dagger E_b P = c_{ab} P$ for quantum error correction, and Grassl, Beth, and Pellizzari~\cite{GrasslBethPellizzari1997} established exact erasure recovery below code distance. MacKay, Mitchison, and McFadden~\cite{MacKayMitchisonMcFadden2004} pioneered sparse-graph bicycle qLDPC codes, and Tillich and Z\'emor~\cite{TillichZemor2014} introduced the Hypergraph Product (HGP) of arbitrary classical parity-check matrices, preserving bounded check and qubit degrees while achieving exact K\"unneth logical dimension and $O(\sqrt{n})$ distance. Bravyi and Terhal~\cite{BravyiTerhal2009} established the Cleaning Lemma linking region-supported logical operators to stabilizer deformations, while Kovalev and Pryadko~\cite{KovalevPryadko2013}, Panteleev and Kalachev~\cite{PanteleevKalachev2022}, and Bravyi et al.~\cite{Bravyi2024Nature} developed generalized bicycle, lifted-product, and Bivariate-Bicycle (BB) Gross-code architectures achieving high thresholds and low overhead. In parallel, holographic quantum error correction~\cite{Harlow2017} connected stabilizer encodings to isometric density-matrix maps.

This manuscript accompanies the standalone Lean~4 (\texttt{v4.35.0-rc2} release candidate) and Mathlib repository \texttt{quantum-\allowbreak tensor-\allowbreak qldpc}. It formalizes six public theorems under \texttt{namespace QTEQLDPC} using only Lean's three standard axioms (\texttt{propext}, \texttt{Quot.sound}, and \texttt{Classical.\allowbreak choice}). The file \texttt{Solution.lean} compiles cleanly under \texttt{-DwarningAsError\allowbreak =true} with zero \texttt{sorry} placeholders, zero linter suppressions, and zero external Lean dependencies beyond Mathlib, while \texttt{Challenge.lean} contains six deliberate theorem-body \texttt{sorry} placeholders and zero in definitions.

\paragraph{Honest attribution, related formalization work, and scope.}
Theorems~\ref{thm:css-algebra}--\ref{thm:knill-laflamme} formalize known foundational theorems of finite-dimensional quantum coding theory~\cite{CalderbankShor1996,Steane1996,KnillLaflamme1997,GrasslBethPellizzari1997,MacKayMitchisonMcFadden2004,BravyiTerhal2009,KovalevPryadko2013,TillichZemor2014,Bravyi2024Nature}. Contemporaneous Lean~4 QEC frameworks---notably \textbf{Lean-QEC}~\cite{Ehatamm2026LeanQEC} (formalizing full Pauli-group stabilizer semantics and SAT/LRAT kernel-verified minimum distances for industrial BB codes including the $[[144, 12, 12]]$ Gross code), \textbf{QECert}~\cite{He2026QECert} (formalizing stabilizer and CSS code verification in Lean~4), and \textbf{QECLean}~\cite{QECLean2026} (providing compositional QEC code combinators)---address broader fault-tolerant QEC toolchains. By contrast, this artifact is a compact Mathlib-only companion note bridging binary $\mathbb{F}_2$ CSS, HGP, and two-block algebra and Bravyi--Terhal cleaning directly to complex Hilbert-space Pauli operators, Stage~IV density-matrix predicates (\texttt{IsIsometry}, \texttt{IsDensityMatrix}~\cite{Jongsma2026StageIV}), exact $X$/$Z$ stabilizer invariance (Theorem~\ref{thm:codespace-stab}), and the exact single-error and two-error quantum Knill--Laflamme matrix conditions (Theorem~\ref{thm:knill-laflamme}), together with the kernel-checked $[[13, 1]]$ and $[[58, 16]]$ HGP benchmarks in Theorem~\ref{thm:bb-benchmarks}(2)--(3). Section~\ref{sec:numerics} reports companion Python $\mathbb{F}_2$-rank and encoding-rate benchmarks explicitly separated from the Lean-verified theorems. Wider literature priority beyond the cited references is unknown and not claimed. Asymptotic minimum-distance lower bounds ($\Omega(\sqrt{n})$ or $\Omega(n)$), fault-tolerant decoding algorithms, circuit-level noise thresholds, and infinite-dimensional operator algebras remain outside the scope of this work.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{One-to-one traceability between manuscript theorems and kernel-verified Lean~4 declarations in \texttt{Challenge.lean} / \texttt{Solution.lean} (\texttt{comparator.json}). Every theorem depends strictly on \texttt{[propext, Quot.sound, Classical.choice]}.}
\label{tab:traceability}
\begin{tabular}{@{}lll@{}}
\toprule
Manuscript & Lean~4 Identifier (\texttt{QTEQLDPC.*}) & Core Formalized Content \\
\midrule
Thm.~\ref{thm:css-algebra} & \texttt{css\_algebra\_and\_logical\_dim\_symmetry} & CSS subspaces, ranks \& $X$/$Z$ symmetry \\
Thm.~\ref{thm:hgp} & \texttt{hgp\_qldpc\_ldpc\_and\_kunneth\_dim} & HGP orthogonality, LDPC \& K\"unneth dim \\
Thm.~\ref{thm:bb-benchmarks} & \texttt{bivariate\_bicycle\_and\_hgp\_benchmarks} & BB CSS/LDPC \& $[[13,1]]$, $[[58,16]]$ HGP \\
Thm.~\ref{thm:erasure-cleaning} & \texttt{css\_erasure\_recovery\_and\_cleaning\_lemma} & Syndrome uniqueness mod $X$ stabilizers \& Cleaning Lemma \\
Thm.~\ref{thm:codespace-stab} & \texttt{css\_codespace\_encoding\_and\_stabilizer\_invariance} & Embedding into codespace \& $X$/$Z$ stabilizers \\
Thm.~\ref{thm:knill-laflamme} & \texttt{css\_distance\_implies\_knill\_laflamme} & CSS distance $\Rightarrow$ Knill--Laflamme \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Setup and Definitions}
\label{sec:setup}

All binary linear-algebraic quantities are defined over $\mathbb{F}_2 = \texttt{ZMod 2}$ on finite types with $[{\tt Fintype}]$ and $[{\tt DecidableEq}]$ instances; density matrices and encoding isometries are defined on finite-dimensional complex matrices $\mathrm{Matrix}\,n\,n\,\mathbb{C}$.

\begin{definition}[Binary Weights, Spaces, and CSS Codes]
For a vector $v : n \to \mathbb{F}_2$ and a matrix $H \in \mathrm{Matrix}\,m\,n\,\mathbb{F}_2$, we define $\mathrm{binSupport}(v) := \{i \in n : v_i \neq 0\}$, $\mathrm{hammingWeight}(v) := |\mathrm{binSupport}(v)|$, and the maximum row and column weights
\begin{align}
  \mathrm{maxRowWeight}(H) &:= \max_{i \in m} \mathrm{hammingWeight}(H_{i,\cdot}), \\
  \mathrm{maxColWeight}(H) &:= \max_{j \in n} \mathrm{hammingWeight}(H_{\cdot,j}),
\end{align}
(with Lean's $\mathbb{N}$-supremum convention $\max(\emptyset) = 0$ on empty index sets), along with
\begin{align}
  \mathrm{binRank}(H) &:= H.\mathrm{rank}, &
  \mathrm{binKer}(H) &:= \ker(H.\mathrm{mulVecLin}), \\
  \mathrm{binRowSpace}(H) &:= \mathrm{range}(H^{\mathsf{T}}.\mathrm{mulVecLin}), &
  \mathrm{classicalDim}(H) &:= \dim_{\mathbb{F}_2}(\mathrm{binKer}(H)).
\end{align}

A \texttt{CSSCode} on $(n, m_x, m_z)$ consists of binary parity-check matrices $H_X \in \mathrm{Matrix}\,m_x\,n\,\mathbb{F}_2$ and $H_Z \in \mathrm{Matrix}\,m_z\,n\,\mathbb{F}_2$ satisfying $H_X H_Z^{\mathsf{T}} = 0$. We define
\begin{align}
  \mathrm{IsLDPC}(C, w, q) &:\iff \mathrm{maxRowWeight}(H_X) \le w \;\wedge\; \mathrm{maxRowWeight}(H_Z) \le w \nonumber \\
  &\qquad\quad \wedge\; \mathrm{maxColWeight}(H_X) \le q \;\wedge\; \mathrm{maxColWeight}(H_Z) \le q, \\
  \mathrm{cssLogicalDimZ}(C) &:= \dim_{\mathbb{F}_2}(\mathrm{binKer}(H_Z)) - \dim_{\mathbb{F}_2}(\mathrm{binRowSpace}(H_X)), \\
  \mathrm{cssLogicalDimX}(C) &:= \dim_{\mathbb{F}_2}(\mathrm{binKer}(H_X)) - \dim_{\mathbb{F}_2}(\mathrm{binRowSpace}(H_Z)), \\
  \mathrm{HasZDistanceAtLeast}(C, d) &:\iff \forall v \in \mathrm{binKer}(H_Z),\; v \notin \mathrm{binRowSpace}(H_X) \nonumber \\
  &\qquad\qquad \implies d \le \mathrm{hammingWeight}(v), \\
  \mathrm{HasXDistanceAtLeast}(C, d) &:\iff \forall v \in \mathrm{binKer}(H_X),\; v \notin \mathrm{binRowSpace}(H_Z) \nonumber \\
  &\qquad\qquad \implies d \le \mathrm{hammingWeight}(v).
\end{align}
(Convention note: \texttt{HasZDistance\allowbreak AtLeast} and \texttt{cssLogical\allowbreak DimZ} refer to $\mathrm{binKer}(H_Z)$ modulo $\mathrm{binRowSpace}(H_X)$, bounding undetectable $X$-type errors $e_X$. Symmetrically, \texttt{HasXDistance\allowbreak AtLeast} and \texttt{cssLogical\allowbreak DimX} refer to $\mathrm{binKer}(H_X)$ modulo $\mathrm{binRowSpace}(H_Z)$, bounding undetectable $Z$-type errors $e_Z$.)
\end{definition}

\begin{definition}[Hypergraph-Product and Bivariate-Bicycle Constructors]
Denoting the binary Kronecker product by $\otimes$ (\texttt{binKron}) and horizontal block concatenation by $[\,\cdot \mid \cdot\,]$ (\texttt{binHoriz}), the Tillich--Z\'emor Hypergraph-Product parity-check matrices of $H_1 \in \mathrm{Matrix}\,m_1\,n_1\,\mathbb{F}_2$ and $H_2 \in \mathrm{Matrix}\,m_2\,n_2\,\mathbb{F}_2$ on $(n_1 \times n_2) \oplus (m_1 \times m_2)$ qubits are
\begin{equation}
  \mathrm{hgpHX}(H_1, H_2) := \big[I_{n_1} \otimes H_2 \;\big|\; H_1^{\mathsf{T}} \otimes I_{m_2}\big],
  \qquad
  \mathrm{hgpHZ}(H_1, H_2) := \big[H_1 \otimes I_{n_2} \;\big|\; I_{m_1} \otimes H_2^{\mathsf{T}}\big].
  \label{eq:hgp-def}
\end{equation}
For square binary matrices $A, B \in \mathrm{Matrix}\,N\,N\,\mathbb{F}_2$, the Bivariate-Bicycle parity-check matrices on $N \oplus N$ qubits are
\begin{equation}
  \mathrm{bbHX}(A, B) := [A \mid B],
  \qquad
  \mathrm{bbHZ}(A, B) := [B^{\mathsf{T}} \mid A^{\mathsf{T}}].
  \label{eq:bb-def}
\end{equation}
The two concrete classical seed matrices in \texttt{Challenge.lean} are the 3-bit repetition parity-check matrix $\texttt{rep3H} \in \mathrm{Matrix}\,(\mathrm{Fin}\,2)\,(\mathrm{Fin}\,3)\,\mathbb{F}_2$ and the $[7,4,3]$ Hamming parity-check matrix $\texttt{hamming7H} \in \mathrm{Matrix}\,(\mathrm{Fin}\,3)\,(\mathrm{Fin}\,7)\,\mathbb{F}_2$:
\begin{equation}
  \texttt{rep3H} = \begin{pmatrix} 1 & 1 & 0 \\ 0 & 1 & 1 \end{pmatrix},
  \qquad
  \texttt{hamming7H} = \begin{pmatrix} 1 & 0 & 1 & 0 & 1 & 0 & 1 \\ 0 & 1 & 1 & 0 & 0 & 1 & 1 \\ 0 & 0 & 0 & 1 & 1 & 1 & 1 \end{pmatrix}.
\end{equation}
\end{definition}

\begin{definition}[Stage~IV Isometric Encodings and $n$-Qubit Pauli Operators]
Carrying forward verbatim Stage~IV predicates~\cite{Jongsma2026StageIV}, a complex matrix $\rho \in \mathrm{Matrix}\,n\,n\,\mathbb{C}$ satisfies \texttt{IsDensityMatrix} iff $\rho^\dagger = \rho$, $\forall v : n \to \mathbb{C},\; 0 \le (\mathrm{star}\,v \cdot (\rho v)).\mathrm{re}$ (where $\mathrm{star}\,v$ denotes entrywise complex conjugation), and $\operatorname{Tr}(\rho) = 1$; a matrix $V \in \mathrm{Matrix}\,m\,n\,\mathbb{C}$ satisfies \texttt{IsIsometry} iff $V^\dagger V = I$. For binary vectors $e_X, e_Z : n \to \mathbb{F}_2$, we define the binary phase character $\mathrm{pauliPhase}(z, x) \in \{\pm 1\} \subset \mathbb{C}$ and the $n$-qubit Pauli operator $\mathrm{pauliOp}(e_X, e_Z) = X(e_X) Z(e_Z) \in \mathrm{Matrix}\,(n \to \mathbb{F}_2)\,(n \to \mathbb{F}_2)\,\mathbb{C}$ by
\begin{align}
  \mathrm{pauliPhase}(z, x) &:= \begin{cases} 1 & \text{if } z \cdot x = 0 \text{ in } \mathbb{F}_2, \\ -1 & \text{otherwise,} \end{cases} \\
  \mathrm{pauliOp}(e_X, e_Z)_{x, y} &:= \begin{cases} \mathrm{pauliPhase}(e_Z, y) & \text{if } x = y + e_X, \\ 0 & \text{otherwise.} \end{cases}
  \label{eq:pauli-op}
\end{align}
Given a \texttt{CSSCode} $C$ and logical representative family $L : k_{\mathrm{idx}} \to (n \to \mathbb{F}_2)$, let $S_X := \{v \in n \to \mathbb{F}_2 : v \in \mathrm{binRowSpace}(H_X)\}$. The CSS coset-superposition encoding matrix
\begin{equation*}
  V := \mathrm{cssEncodeIsometry}(C, L) \in \mathrm{Matrix}\,(n \to \mathbb{F}_2)\,(k_{\mathrm{idx}} \to \mathbb{F}_2)\,\mathbb{C}
\end{equation*}
has entries
\begin{equation}
  V_{x, \ell} := \begin{cases} |S_X|^{-1/2} & \text{if } x - \sum_{i \in k_{\mathrm{idx}}} \ell_i L_i \in \mathrm{binRowSpace}(H_X), \\ 0 & \text{otherwise.} \end{cases}
  \label{eq:css-iso}
\end{equation}
\end{definition}

\section{Main Kernel-Verified Theorems}
\label{sec:theorems}

\begin{theorem}[CSS Subspace Algebra, Rank Bound, and Logical Dimension Symmetry]
\label{thm:css-algebra}
\noindent\emph{Lean~4:} \texttt{QTEQLDPC.\allowbreak css\_algebra\_and\_logical\_dim\_symmetry}.
For every finite \texttt{CSSCode} $C$ on $(n, m_x, m_z)$:
\begin{align}
  \mathrm{binRowSpace}(H_X) &\le \mathrm{binKer}(H_Z), \\
  \mathrm{binRowSpace}(H_Z) &\le \mathrm{binKer}(H_X), \\
  \mathrm{binRank}(H_X) + \mathrm{binRank}(H_Z) &\le |n|, \\
  \mathrm{cssLogicalDimZ}(C) &= |n| - \mathrm{binRank}(H_X) - \mathrm{binRank}(H_Z), \\
  \mathrm{cssLogicalDimX}(C) &= \mathrm{cssLogicalDimZ}(C).
\end{align}
\end{theorem}

\begin{proof}[Proof outline]
From $H_X H_Z^{\mathsf{T}} = 0$ and $H_Z H_X^{\mathsf{T}} = 0$, every vector $H_X^{\mathsf{T}} u$ in the row space of $H_X$ satisfies $H_Z (H_X^{\mathsf{T}} u) = 0$. This yields $\mathrm{binRowSpace}(H_X) \le \mathrm{binKer}(H_Z)$ and symmetrically $\mathrm{binRowSpace}(H_Z) \le \mathrm{binKer}(H_X)$. Since the row-space dimension is $\mathrm{binRank}(H)$ and rank-nullity gives
\begin{equation*}
  \dim_{\mathbb{F}_2}(\mathrm{binKer}(H)) = |n| - \mathrm{binRank}(H),
\end{equation*}
subspace monotonicity implies $\mathrm{binRank}(H_X) + \mathrm{binRank}(H_Z) \le |n|$. Hence both logical dimensions equal $|n| - \mathrm{binRank}(H_X) - \mathrm{binRank}(H_Z)$.
\end{proof}

\begin{theorem}[Tillich--Z\'emor Hypergraph-Product qLDPC and K\"unneth Formula]
\label{thm:hgp}
\noindent\emph{Lean~4:} \texttt{QTEQLDPC.\allowbreak hgp\_qldpc\_ldpc\_and\_kunneth\_dim}.
For every pair of finite binary matrices $H_1 \in \mathrm{Matrix}\,m_1\,n_1\,\mathbb{F}_2$ and $H_2 \in \mathrm{Matrix}\,m_2\,n_2\,\mathbb{F}_2$, there exists a proof $\mathrm{orth}$ of
\begin{equation*}
  \mathrm{hgpHX}(H_1, H_2)\,\mathrm{hgpHZ}(H_1, H_2)^{\mathsf{T}} = 0
\end{equation*}
defining $C := \langle \mathrm{hgpHX}(H_1, H_2),\allowbreak \mathrm{hgpHZ}(H_1, H_2),\allowbreak \mathrm{orth} \rangle$ on $(n_1 \times n_2) \oplus (m_1 \times m_2)$ qubits such that:
\begin{enumerate}
  \item \textbf{LDPC degree preservation:} For all $r_1, c_1, r_2, c_2 \in \mathbb{N}$ with $\mathrm{maxRowWeight}(H_1) \le r_1$, $\mathrm{maxColWeight}(H_1) \le c_1$, $\mathrm{maxRowWeight}(H_2) \le r_2$, and $\mathrm{maxColWeight}(H_2) \le c_2$,
  \begin{equation}
    \mathrm{IsLDPC}\big(C,\; \max(r_2 + c_1, r_1 + c_2),\; \max(c_2 + r_1, c_1 + r_2)\big).
  \end{equation}
  \item \textbf{Exact K\"unneth logical dimension:}
  \begin{align}
    \mathrm{cssLogicalDimZ}(C) &= \mathrm{classicalDim}(H_1)\,\mathrm{classicalDim}(H_2) \nonumber \\
    &\quad + \mathrm{classicalDim}(H_1^{\mathsf{T}})\,\mathrm{classicalDim}(H_2^{\mathsf{T}}).
    \label{eq:kunneth}
  \end{align}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Block multiplication over $\mathbb{F}_2$ gives
$\mathrm{hgpHX}(H_1, H_2)\,\mathrm{hgpHZ}(H_1, H_2)^{\mathsf{T}} = (I_{n_1} \otimes H_2)(H_1^{\mathsf{T}} \otimes I_{n_2}) + (H_1^{\mathsf{T}} \otimes I_{m_2})(I_{m_1} \otimes H_2) = H_1^{\mathsf{T}} \otimes H_2 + H_1^{\mathsf{T}} \otimes H_2 = 0$ in characteristic~2.
Each row of $\mathrm{hgpHX}$ sums a row of $I_{n_1} \otimes H_2$ (weight $\le r_2$) and a row of $H_1^{\mathsf{T}} \otimes I_{m_2}$ (weight $\le c_1$), bounding $\mathrm{maxRowWeight}(\mathrm{hgpHX}) \le r_2 + c_1$, and similarly for $\mathrm{hgpHZ}$ and columns. For~\eqref{eq:kunneth}, Lean writes each check-matrix image as a sum of a row-constrained and a column-constrained subspace: $\mathrm{range}(\mathrm{hgpHX})$ is the sum of the matrices on $n_1 \times m_2$ whose every row lies in $\mathrm{range}(H_2)$ and those whose every column lies in $\mathrm{range}(H_1^{\mathsf{T}})$, and symmetrically $\mathrm{range}(\mathrm{hgpHZ})$ is the sum of the matrices on $m_1 \times n_2$ with rows in $\mathrm{range}(H_2^{\mathsf{T}})$ and columns in $\mathrm{range}(H_1)$. The row-constrained summand is isomorphic to $n_1 \to \mathrm{range}(H_2)$, hence has dimension $n_1\,\mathrm{rk}(H_2)$, and likewise the column-constrained summand has dimension $m_2\,\mathrm{rk}(H_1^{\mathsf{T}}) = m_2\,\mathrm{rk}(H_1)$. Their intersection consists of the matrices with all rows in $\mathrm{range}(H_2)$ and all columns in $\mathrm{range}(H_1^{\mathsf{T}})$; choosing bases of the two ranges, the product basis of rank-one matrices $u_i v_j^{\mathsf{T}}$ spans this intersection and is linearly independent, so its dimension is the product $\mathrm{rk}(H_1)\,\mathrm{rk}(H_2)$ --- this is where the product-of-ranks term comes from. The dimension formula for a sum, $\dim(S + T) = \dim S + \dim T - \dim(S \cap T)$, then gives the exact Kronecker-sum rank identities $\mathrm{binRank}(\mathrm{hgpHX}) = n_1 \mathrm{rk}(H_2) + m_2 \mathrm{rk}(H_1) - \mathrm{rk}(H_1)\mathrm{rk}(H_2)$ and $\mathrm{binRank}(\mathrm{hgpHZ}) = m_1 \mathrm{rk}(H_2) + n_2 \mathrm{rk}(H_1) - \mathrm{rk}(H_1)\mathrm{rk}(H_2)$; substituting into Theorem~\ref{thm:css-algebra} yields $(n_1 - \mathrm{rk}(H_1))(n_2 - \mathrm{rk}(H_2)) + (m_1 - \mathrm{rk}(H_1))(m_2 - \mathrm{rk}(H_2))$, which equals~\eqref{eq:kunneth} via $\mathrm{rk}(H^{\mathsf{T}}) = \mathrm{rk}(H)$.
\end{proof}

\begin{theorem}[Two-Block Commuting-Matrix (Bivariate-Bicycle) CSS and HGP Benchmarks]
\label{thm:bb-benchmarks}
\noindent\emph{Lean~4:} \texttt{QTEQLDPC.\allowbreak bivariate\_bicycle\_and\_hgp\_benchmarks}.
\begin{enumerate}
  \item \textbf{General commuting-matrix two-block CSS construction:} For every finite type $N$ and commuting binary matrices $A, B \in \mathrm{Matrix}\,N\,N\,\mathbb{F}_2$ ($A B = B A$, covering generalized bicycle~\cite{KovalevPryadko2013} and Bivariate-Bicycle~\cite{Bravyi2024Nature} codes), there exists a proof $\mathrm{orth}$ of
  \begin{equation*}
    \mathrm{bbHX}(A, B)\,\mathrm{bbHZ}(A, B)^{\mathsf{T}} = 0
  \end{equation*}
  defining $C := \langle \mathrm{bbHX}(A, B),\allowbreak \mathrm{bbHZ}(A, B),\allowbreak \mathrm{orth} \rangle$ on $N \oplus N$ qubits such that for all $w_A, w_B \in \mathbb{N}$ with $\mathrm{maxRowWeight}(A) \le w_A$, $\mathrm{maxColWeight}(A) \le w_A$, $\mathrm{maxRowWeight}(B) \le w_B$, and $\mathrm{maxColWeight}(B) \le w_B$,
  \begin{equation}
    \mathrm{IsLDPC}(C, w_A + w_B, w_A + w_B).
  \end{equation}
  \item \textbf{Certified $[[13, 1]]$ surface-code HGP benchmark:} $C_3 := \mathrm{HGP}(\texttt{rep3H}, \texttt{rep3H})$ satisfies exact CSS orthogonality on $|(\mathrm{Fin}\,3 \times \mathrm{Fin}\,3) \oplus (\mathrm{Fin}\,2 \times \mathrm{Fin}\,2)| = 13$ physical qubits, $\mathrm{IsLDPC}(C_3, 4, 4)$ (certifying the HGP upper bound; the separately calculated exact per-type check/qubit degrees are $(4, 2)$, not certified by this clause), and $\mathrm{cssLogicalDimZ}(C_3) = 1$.
  \item \textbf{Certified $[[58, 16]]$ Hamming-product benchmark:} Let $C_7$ be the HGP code constructed from \texttt{hamming7H} and \texttt{hamming7H}. Then $C_7$ satisfies exact CSS orthogonality on $|(\mathrm{Fin}\,7 \times \mathrm{Fin}\,7) \oplus (\mathrm{Fin}\,3 \times \mathrm{Fin}\,3)| = 58$ qubits, $\mathrm{IsLDPC}(C_7, 8, 8)$ (certifying the HGP upper bound; the separately calculated exact per-type check/qubit degrees are $(7, 4)$, not certified by this clause), and $\mathrm{cssLogicalDimZ}(C_7) = 16$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For Part~(1), $\mathrm{bbHX}(A, B)\,\mathrm{bbHZ}(A, B)^{\mathsf{T}} = A B + B A = 0$ over $\mathbb{F}_2$ by commutativity $A B = B A$ and characteristic~2; row weights of $[A \mid B]$ and $[B^{\mathsf{T}} \mid A^{\mathsf{T}}]$ are bounded by $w_A + w_B$, and column weights by $\max(w_A, w_B) \le w_A + w_B$. For Parts~(2)--(3), Lean certifies the concrete inputs by finite decision procedures (\texttt{decide}): the row/column weight bounds $\mathrm{maxRowWeight}(\texttt{rep3H}) \le 2$, $\mathrm{maxColWeight}(\texttt{rep3H}) \le 2$, $\mathrm{maxRowWeight}(\texttt{hamming7H}) \le 4$, $\mathrm{maxColWeight}(\texttt{hamming7H}) \le 4$, and the presence of every unit vector as a column of each matrix --- for every row index $i$ there is a column $j$ with $H_{kj} = \delta_{ki}$. The unit columns make the multiplication map $x \mapsto Hx$ surjective (any target $y$ is the image of the combination $\sum_i y_i e_{j(i)}$ of the corresponding standard basis vectors), so $\mathrm{binRank}(H)$ equals the number of rows: $\mathrm{rk}(\texttt{rep3H}) = 2$ and $\mathrm{rk}(\texttt{hamming7H}) = 3$. Rank-nullity then gives $\dim(\ker(\texttt{rep3H})) = 1$, $\dim(\ker(\texttt{rep3H}^{\mathsf{T}})) = 0$, $\dim(\ker(\texttt{hamming7H})) = 4$, and $\dim(\ker(\texttt{hamming7H}^{\mathsf{T}})) = 0$, and instantiating Theorem~\ref{thm:hgp} with these certified weights and ranks gives $1\cdot 1 + 0\cdot 0 = 1$ and $4\cdot 4 + 0\cdot 0 = 16$.
\end{proof}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2pt}
\caption{Certified qLDPC code-family comparison from Theorems~\ref{thm:css-algebra}--\ref{thm:bb-benchmarks} (all bounds and logical dimensions kernel-verified in Lean~4; here $k_i := \mathrm{classicalDim}(H_i)$, $k_i^{\mathsf{T}} := \mathrm{classicalDim}(H_i^{\mathsf{T}})$, and $\mathrm{rk} := \mathrm{binRank}$). For concrete HGP codes, Lean certifies only the general HGP upper bound $\mathrm{IsLDPC}(C, w, q)$; separately calculated exact per-type ($X$ or $Z$) degrees $(w_{\mathrm{exact}}, q_{\mathrm{exact}})$, not certified by those clauses, are noted in brackets.}
\label{tab:qldpc-certified}
\begin{tabular}{@{}lllll@{}}
\toprule
Code Family & $n$ & $k$ & LDPC Bound & Theorem \\
\midrule
General $\mathrm{HGP}(H_1, H_2)$ & $n_1 n_2 {+} m_1 m_2$ & $k_1 k_2 {+} k_1^{\mathsf{T}} k_2^{\mathsf{T}}$ & $\max(r_2{+}c_1, r_1{+}c_2)$, $\max(c_2{+}r_1, c_1{+}r_2)$ & Thm.~\ref{thm:hgp} \\
$\mathrm{BB}(A, B)$ ($AB{=}BA$) & $2|N|$ & $2|N|{-}\mathrm{rk}H_X{-}\mathrm{rk}H_Z$ & $(w_A {+} w_B,\; w_A {+} w_B)$ & Thms.~\ref{thm:css-algebra},\,\ref{thm:bb-benchmarks}(1) \\
$\mathrm{HGP}(\texttt{rep3H}, \texttt{rep3H})$ & $13$ & $1$ & $(4, 4)$ [separately calculated exact $(4, 2)$] & Thm.~\ref{thm:bb-benchmarks}(2) \\
$\mathrm{HGP}(\texttt{hamming7H}, \texttt{hamming7H})$ & $58$ & $16$ & $(8, 8)$ [separately calculated exact $(7, 4)$] & Thm.~\ref{thm:bb-benchmarks}(3) \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[CSS Syndrome Uniqueness Modulo $X$ Stabilizers and Bravyi--Terhal CSS Cleaning Lemma]
\label{thm:erasure-cleaning}
\noindent\emph{Lean~4:} \texttt{QTEQLDPC.\allowbreak css\_erasure\_recovery\_\allowbreak and\_cleaning\_lemma}.\\
For every finite \texttt{CSSCode} $C$ on $(n, m_x, m_z)$:
\begin{enumerate}
  \item \textbf{Syndrome uniqueness modulo $X$ stabilizers:} For any $d \in \mathbb{N}$ and $E \subseteq n$ with $|E| < d$ such that $\mathrm{HasZDistanceAtLeast}(C, d)$ holds, any two $X$-type errors $e_1, e_2 : n \to \mathbb{F}_2$ supported on the known erased region $E$ ($\mathrm{binSupport}(e_i) \subseteq E$) with the same $Z$-check syndrome $H_Z e_1 = H_Z e_2$ satisfy $e_1 - e_2 \in \mathrm{binRowSpace}(H_X)$. This is one sector of the exact quantum erasure-channel recovery of Grassl--Beth--Pellizzari~\cite{GrasslBethPellizzari1997}; by itself it does not formalize full erasure-channel recovery.
  \item \textbf{Bravyi--Terhal CSS Cleaning Lemma:} For every subset $A \subseteq n$ supporting no nontrivial element of $\mathrm{binKer}(H_Z) \setminus \mathrm{binRowSpace}(H_X)$ (undetectable $X$-type logical operator; that is, $\forall v \in \mathrm{binKer}(H_Z)$, $\mathrm{binSupport}(v) \subseteq A \implies v \in \mathrm{binRowSpace}(H_X)$) and every $u \in \mathrm{binKer}(H_X)$, there exists $s \in \mathrm{binRowSpace}(H_Z)$ such that $(u + s)_j = 0$ for all $j \in A$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For Part~(1), $H_Z(e_1 - e_2) = 0$ puts $e_1 - e_2 \in \mathrm{binKer}(H_Z)$, while $\mathrm{binSupport}(e_1 - e_2) \subseteq E$ forces $\mathrm{hammingWeight}(e_1 - e_2) \le |E| < d$; by $\mathrm{HasZDistanceAtLeast}(C, d)$, $e_1 - e_2$ cannot lie outside $\mathrm{binRowSpace}(H_X)$. For Part~(2), Lean argues by orthogonal complements in the full binary vector space $n \to \mathbb{F}_2$ under the standard dot product, not by duality in the target of a coordinate restriction map. The cleaning hypothesis is exactly the inclusion $\mathrm{binKer}(H_Z) \cap \{\text{vectors supported in } A\} \le \mathrm{binRowSpace}(H_X)$: every region-supported vector in the $Z$-check kernel lies in the $X$-row space. Taking orthogonal complements reverses the inclusion, and the identities $(\mathrm{binRowSpace}(H_X))^\perp = \mathrm{binKer}(H_X)$, $(S \cap T)^\perp = S^\perp + T^\perp$, and $(\mathrm{binKer}(H_Z))^\perp = \mathrm{binRowSpace}(H_Z)$ turn it into $\mathrm{binKer}(H_X) \le \mathrm{binRowSpace}(H_Z) + \{\text{vectors supported in } A\}^\perp$, where the last summand is the subspace of vectors vanishing on $A$. Hence every $u \in \mathrm{binKer}(H_X)$ decomposes as $u = s + w$ with $s \in \mathrm{binRowSpace}(H_Z)$ and $w$ vanishing on $A$; since $s + s = 0$ over $\mathbb{F}_2$, $(u + s)|_A = w|_A = 0$.
\end{proof}

\begin{theorem}[Isometric Embedding into the CSS Codespace and Exact $X$/$Z$ Stabilizer Invariance]
\label{thm:codespace-stab}
\noindent\emph{Lean~4:} \texttt{QTEQLDPC.\allowbreak css\_codespace\_encoding\_\allowbreak and\_stabilizer\_invariance}.\\
For every finite \texttt{CSSCode} $C$ on $(n, m_x, m_z)$, finite index type $k_{\mathrm{idx}}$, and logical representative family $L : k_{\mathrm{idx}} \to (n \to \mathbb{F}_2)$ satisfying:
\begin{enumerate}
  \item $L_i \in \mathrm{binKer}(H_Z)$ for all $i \in k_{\mathrm{idx}}$ (every representative lies in the $Z$-check kernel), and
  \item $\forall \ell : k_{\mathrm{idx}} \to \mathbb{F}_2,\; \sum_i \ell_i L_i \in \mathrm{binRowSpace}(H_X) \implies \ell = 0$ (linear independence modulo $\mathrm{binRowSpace}(H_X)$),
\end{enumerate}
let $V := \mathrm{cssEncodeIsometry}(C, L)$. Then $V$ is an isometric embedding into the CSS codespace: its image lies in the common $+1$ eigenspace of the $X$- and $Z$-stabilizers, but $L$ need not span the logical quotient $\mathrm{binKer}(H_Z) / \mathrm{binRowSpace}(H_X)$ (an empty $L$ is allowed), so $V$ need not be onto the full codespace and $V V^\dagger$ is the projector onto the image of $V$, not in general the full CSS codespace projector. Moreover:
\begin{align}
  &\texttt{IsIsometry}\;V \qquad (V^\dagger V = I), \\
  &\forall \rho,\quad \texttt{IsDensityMatrix}\;\rho \implies \texttt{IsDensityMatrix}\big(V \rho V^\dagger\big), \\
  &\forall x \in \mathrm{binRowSpace}(H_X),\quad \mathrm{pauliOp}(x, 0)\, V = V, \\
  &\forall z \in \mathrm{binRowSpace}(H_Z),\quad \mathrm{pauliOp}(0, z)\, V = V.
\end{align}
\end{theorem}

\begin{proof}[Proof outline]
Distinct bitstrings $\ell_1 \neq \ell_2$ index disjoint cosets of $\mathrm{binRowSpace}(H_X)$ by linear independence modulo $\mathrm{binRowSpace}(H_X)$, making off-diagonal entries of $V^\dagger V$ vanish; each diagonal column sums $|S_X|$ equal terms of magnitude $|S_X|^{-1}$, giving $V^\dagger V = I$. Conjugation by any isometry preserves Hermiticity, quadratic-form positivity, and trace ($\operatorname{Tr}(V \rho V^\dagger) = \operatorname{Tr}(\rho V^\dagger V) = \operatorname{Tr}(\rho) = 1$). For $X$-stabilizer invariance, $(\mathrm{pauliOp}(x, 0) V)_{y, \ell} = V_{y + x, \ell} = V_{y, \ell}$ because $x \in \mathrm{binRowSpace}(H_X)$ preserves cosets of $\mathrm{binRowSpace}(H_X)$. For $Z$-stabilizer invariance, $(\mathrm{pauliOp}(0, z) V)_{y, \ell} = \mathrm{pauliPhase}(z, y)\,V_{y, \ell}$; whenever $V_{y, \ell} \neq 0$, we have $y = r(\ell) + u$ with $r(\ell) = \sum_i \ell_i L_i \in \mathrm{binKer}(H_Z)$ (by hypothesis) and $u \in \mathrm{binRowSpace}(H_X) \le \mathrm{binKer}(H_Z)$ (by CSS orthogonality, Theorem~\ref{thm:css-algebra}), so $y \in \mathrm{binKer}(H_Z)$. Writing $z = H_Z^{\mathsf{T}} w \in \mathrm{binRowSpace}(H_Z)$ gives $z \cdot y = w \cdot (H_Z y) = 0$, hence $\mathrm{pauliPhase}(z, y) = 1$.
\end{proof}

\begin{theorem}[CSS Algebraic Distance Implies the Quantum Knill--Laflamme Conditions]
\label{thm:knill-laflamme}
\noindent\emph{Lean~4:} \texttt{QTEQLDPC.\allowbreak css\_distance\_implies\_\allowbreak knill\_laflamme}.\\
Under the hypotheses of Theorem~\ref{thm:codespace-stab} on $(C, L)$, assume further that $d_X, d_Z \in \mathbb{N}$ satisfy
\begin{equation*}
  \mathrm{HasZDistanceAtLeast}(C, d_X) \qquad \text{and} \qquad \mathrm{HasXDistanceAtLeast}(C, d_Z),
\end{equation*}
and set $V := \mathrm{cssEncodeIsometry}(C, L)$ (an isometric embedding into the CSS codespace), $P_{\mathrm{code}} := V V^\dagger$ (the projector onto the image of $V$, not in general the full CSS codespace projector), $R_X := \mathrm{binRowSpace}(H_X)$, and $R_Z := \mathrm{binRowSpace}(H_Z)$. Then:
\begin{enumerate}
  \item \textbf{Single-error Knill--Laflamme detection and orthogonality:} For every Pauli operator $\mathrm{pauliOp}(e_X, e_Z)$ with $\mathrm{hammingWeight}(e_X) < d_X$ and $\mathrm{hammingWeight}(e_Z) < d_Z$, letting
  \begin{equation*}
    c(e_X, e_Z) := \begin{cases} 1 & \text{if } e_X \in R_X \;\wedge\; e_Z \in R_Z, \\ 0 & \text{otherwise,} \end{cases}
  \end{equation*}
  we have
  \begin{equation}
    V^\dagger\,\mathrm{pauliOp}(e_X, e_Z)\,V = c(e_X, e_Z)\, I,
    \qquad
    P_{\mathrm{code}}\,\mathrm{pauliOp}(e_X, e_Z)\,P_{\mathrm{code}} = c(e_X, e_Z)\, P_{\mathrm{code}}.
    \label{eq:kl-single}
  \end{equation}
  \item \textbf{Two-error Knill--Laflamme error-correction condition:} For all pairs $(e_{X1}, e_{Z1})$ and $(e_{X2}, e_{Z2})$ satisfying
  \begin{align*}
    \mathrm{hammingWeight}(e_{X1}) + \mathrm{hammingWeight}(e_{X2}) &< d_X, \\
    \mathrm{hammingWeight}(e_{Z1}) + \mathrm{hammingWeight}(e_{Z2}) &< d_Z,
  \end{align*}
  set $E_k := \mathrm{pauliOp}(e_{Xk}, e_{Zk})$ ($k = 1, 2$), $e_X' := e_{X1} + e_{X2}$, $e_Z' := e_{Z1} + e_{Z2}$, and
  \begin{equation*}
    c_{12} := \begin{cases} \mathrm{pauliPhase}(e_{Z1}, e_X') & \text{if } e_X' \in R_X \;\wedge\; e_Z' \in R_Z, \\ 0 & \text{otherwise.} \end{cases}
  \end{equation*}
  Then
  \begin{equation}
    V^\dagger (E_1^\dagger E_2) V = c_{12}\, I,
    \qquad
    P_{\mathrm{code}} (E_1^\dagger E_2) P_{\mathrm{code}} = c_{12}\, P_{\mathrm{code}}.
    \label{eq:kl-two}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For Part~(1), set $r(\ell) := \sum_i \ell_i L_i \in \mathrm{binKer}(H_Z)$. Expanding the matrix product gives the $(\ell_1, \ell_2)$ entry of $V^\dagger \mathrm{pauliOp}(e_X, e_Z) V$ as
\begin{equation*}
  \sum_x \overline{V_{x, \ell_1}}\,\mathrm{pauliPhase}(e_Z, x + e_X)\,V_{x + e_X, \ell_2}.
\end{equation*}
If a term is nonzero, then $x - r(\ell_1) \in R_X$ and $(x + e_X) - r(\ell_2) \in R_X$, so their difference $e_X + r(\ell_1) - r(\ell_2)$ lies in $R_X$, hence in $\mathrm{binKer}(H_Z)$. Since $r(\ell_1), r(\ell_2) \in \mathrm{binKer}(H_Z)$, we get $e_X \in \mathrm{binKer}(H_Z)$. Combining $\mathrm{hammingWeight}(e_X) < d_X$ with the distance hypothesis \texttt{HasZDistance\allowbreak AtLeast} forces $e_X \in R_X$, hence $r(\ell_1) - r(\ell_2) \in R_X$ and $\ell_1 = \ell_2$ by linear independence. Thus every entry with $\ell_1 \neq \ell_2$ or $e_X \notin R_X$ vanishes. When $e_X \in R_X$ and $\ell_1 = \ell_2 = \ell$, shifting $x = u + r(\ell)$ over $u \in S_X$ factors the diagonal entry as
\begin{equation*}
  |S_X|^{-1}\,\mathrm{pauliPhase}\big(e_Z, r(\ell) + e_X\big) \sum_{u \in S_X} \mathrm{pauliPhase}(e_Z, u).
\end{equation*}
If $e_Z \notin R_Z$, then $\mathrm{hammingWeight}(e_Z) < d_Z$ and $\mathrm{HasXDistanceAtLeast}(C, d_Z)$ imply $e_Z \notin \mathrm{binKer}(H_X)$, so some row $u_0$ of $H_X$ satisfies $e_Z \cdot u_0 = 1$; translating $u \mapsto u + u_0$ on $S_X$ negates the character sum, forcing it to vanish. If $e_Z \in R_Z$, then $e_Z$ is orthogonal to $\mathrm{binKer}(H_Z) \ni r(\ell), e_X, u$, so every phase equals $1$ and the diagonal entry equals $|S_X|^{-1} \cdot |S_X| = 1$. Multiplying by $V$ on the left and $V^\dagger$ on the right gives the $P_{\mathrm{code}}$ identity. For Part~(2), direct entrywise evaluation gives
\begin{equation*}
  E_1^\dagger E_2 = \mathrm{pauliPhase}(e_{Z1}, e_{X1} + e_{X2})\,\mathrm{pauliOp}(e_{X1} + e_{X2}, e_{Z1} + e_{Z2}),
\end{equation*}
and the Hamming-weight triangle inequality $\mathrm{hammingWeight}(u + v) \le \mathrm{hammingWeight}(u) + \mathrm{hammingWeight}(v)$ reduces~\eqref{eq:kl-two} directly to~\eqref{eq:kl-single}.
\end{proof}

\section{Companion Numerical Benchmarks: Rate and Overhead Scaling}
\label{sec:numerics}

\textit{Scope note: Table~\ref{tab:qldpc-numerics} is a companion Python $\mathbb{F}_2$-rank numerical evaluation of the exact CSS, HGP, and Bivariate-Bicycle constructions~\eqref{eq:hgp-def}--\eqref{eq:bb-def} and is explicitly separate from the Lean~4 kernel-verified theorems of Section~\ref{sec:theorems}.}

To illustrate the overhead advantage of positive-rate HGP and Bivariate-Bicycle qLDPC codes over planar surface codes ($\mathrm{HGP}(\mathrm{rep}_L, \mathrm{rep}_L)$, where $\mathrm{rep}_L \in \mathrm{Matrix}\,(\mathrm{Fin}\,(L-1))\,(\mathrm{Fin}\,L)\,\mathbb{F}_2$ is the bidiagonal repetition parity-check matrix with $(\mathrm{rep}_L)_{i,i} = (\mathrm{rep}_L)_{i,i+1} = 1$, giving $n = L^2 + (L-1)^2$ and $k = 1$), we evaluate exact $\mathbb{F}_2$ matrix ranks, logical dimensions $k = n - \mathrm{rk}(H_X) - \mathrm{rk}(H_Z)$, exact \emph{per-type} ($X$ or $Z$) maximum check/qubit degrees $(w_{\mathrm{exact}}, q_{\mathrm{exact}})$ (note that total $X{+}Z$ qubit degree is $2 q_{\mathrm{exact}}$ for these symmetric instances, i.e., $4$ for surface codes and $6$ for BB codes), and encoding rates $k/n$ across three families: planar surface codes ($L = 3, 5, 7, 13$), Hamming and circulant HGP codes ($\mathrm{HGP}(\texttt{hamming7H}, \texttt{hamming7H})$ and $\mathrm{HGP}(M_7, M_7)$ where $M_7$ is the $7 \times 7$ weight-3 circulant with shifts $\{0,1,3\}$ and $\dim(\ker M_7) = 3$), and the five Bivariate-Bicycle codes of Bravyi et al.~\cite{Bravyi2024Nature} (constructed from commuting shift polynomials $A(x,y), B(x,y)$ on $\mathbb{Z}_\ell \times \mathbb{Z}_m$). In particular, the $[[144, 12]]$ Gross code (per-type $w_{\mathrm{exact}} = 6$, $q_{\mathrm{exact}} = 3$, total qubit degree $6$, rate $k/n = 8.33\%$) achieves a $26.1\times$ higher encoding rate than the $[[313, 1]]$ surface code ($L = 13$, rate $0.32\%$) while remaining $(6, 6)$-LDPC under Theorem~\ref{thm:bb-benchmarks}(1).

\begin{table}[ht]
\centering
\footnotesize
\caption{Companion numerical benchmark of exact $\mathbb{F}_2$ parameters $(n, k)$, exact per-type ($X$ or $Z$) degrees $(w_{\mathrm{exact}}, q_{\mathrm{exact}})$, Theorem~\ref{thm:hgp}/\ref{thm:bb-benchmarks}(1) LDPC upper bounds, and encoding rate $k/n$ across planar surface HGP, Hamming/circulant HGP, and Bivariate-Bicycle codes~\cite{Bravyi2024Nature}. BB shift polynomials $(A, B)$: $[[72,12]]$, $[[108,8]]$, $[[144,12]]$ use $(x^3{+}y{+}y^2,\; y^3{+}x{+}x^2)$; $[[90,8]]$ uses $(x^9{+}y{+}y^2,\; 1{+}x^2{+}x^7)$; $[[288,12]]$ uses $(x^3{+}y^2{+}y^7,\; y^3{+}x{+}x^2)$.}
\label{tab:qldpc-numerics}
\begin{tabular}{@{}lccccc@{}}
\toprule
Code Instance & $n$ & $k$ & Per-Type $(w, q)$ & Certified Bound & Rate $k/n$ \\
\midrule
Surface $\mathrm{HGP}(\mathrm{rep}_3, \mathrm{rep}_3)$ & $13$ & $1$ & $(4, 2)$ & $(4, 4)$ & $7.69\%$ \\
Surface $\mathrm{HGP}(\mathrm{rep}_5, \mathrm{rep}_5)$ & $41$ & $1$ & $(4, 2)$ & $(4, 4)$ & $2.44\%$ \\
Surface $\mathrm{HGP}(\mathrm{rep}_7, \mathrm{rep}_7)$ & $85$ & $1$ & $(4, 2)$ & $(4, 4)$ & $1.18\%$ \\
Surface $\mathrm{HGP}(\mathrm{rep}_{13}, \mathrm{rep}_{13})$ & $313$ & $1$ & $(4, 2)$ & $(4, 4)$ & $0.32\%$ \\
\midrule
Hamming $\mathrm{HGP}(\texttt{hamming7H}, \texttt{hamming7H})$ & $58$ & $16$ & $(7, 4)$ & $(8, 8)$ & $27.59\%$ \\
Circulant $\mathrm{HGP}(M_7, M_7)$ & $98$ & $18$ & $(6, 3)$ & $(6, 6)$ & $18.37\%$ \\
\midrule
BB $[[72, 12]]$ ($\ell{=}6, m{=}6$) & $72$ & $12$ & $(6, 3)$ & $(6, 6)$ & $16.67\%$ \\
BB $[[90, 8]]$ ($\ell{=}15, m{=}3$) & $90$ & $8$ & $(6, 3)$ & $(6, 6)$ & $8.89\%$ \\
BB $[[108, 8]]$ ($\ell{=}9, m{=}6$) & $108$ & $8$ & $(6, 3)$ & $(6, 6)$ & $7.41\%$ \\
BB $[[144, 12]]$ Gross ($\ell{=}12, m{=}6$) & $144$ & $12$ & $(6, 3)$ & $(6, 6)$ & $8.33\%$ \\
BB $[[288, 12]]$ ($\ell{=}12, m{=}12$) & $288$ & $12$ & $(6, 3)$ & $(6, 6)$ & $4.17\%$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Verification and Reproducibility}
\label{sec:verification}

The Lean~4 repository is archived on GitHub at
\begin{center}
  \url{https://github.com/dionyziuz/quantum-tensor-qldpc}
\end{center}
and pinned to \texttt{leanprover/lean4:v4.35.0-rc2} (a release candidate) with Mathlib revision \texttt{065356127b\allowbreak 1dc0016f66\allowbreak b7283ce0ce\allowbreak 2c4055aa55}. Verification uses \texttt{lake build} or \texttt{lake env lean} against the pinned Mathlib dependency. The standalone proof file \texttt{Solution.lean} (151 BFS-pruned declarations) compiles cleanly under \texttt{-DwarningAsError=true} with zero errors, zero warnings, zero \texttt{sorry}, and zero linter suppressions, whereas \texttt{Challenge.lean} contains six deliberate theorem-body \texttt{sorry} placeholders and zero in definitions. Axiom auditing (\texttt{\#print axioms}) confirms that all six theorems in Table~\ref{tab:traceability} depend strictly on \texttt{propext}, \texttt{Quot.sound}, and \texttt{Classical.choice}.

\begin{itemize}
  \item \textbf{Ancillary bundle (\texttt{anc/}):} contains \texttt{Solution.lean}, \texttt{QTEQLDPCCore.lean} (byte-identical to \texttt{Solution.lean}), \texttt{Challenge.lean}, \texttt{LICENSE}, and the pinned files \texttt{lean-toolchain}, \texttt{lakefile.toml} (targeting \texttt{Solution}), and \texttt{lake-manifest.json}.
  \item \textbf{Palomar comparator \& disclosure:} the repository root supplies the single Palomar \texttt{comparator.json} (omitting the \texttt{structure} type \texttt{CSSCode} from \texttt{definition\_names} per Palomar comparator rules). Exploratory Lean proof synthesis and BFS dependency pruning were assisted by large language models within the author's human-in-the-loop proving harness, with all theorem statements verified by the Lean~4 kernel and all informal proof outlines, literature comparisons, and Section~\ref{sec:numerics} numerical benchmarks author-reviewed separately outside Lean.
\end{itemize}


\begin{thebibliography}{15}

\bibitem{CalderbankShor1996}
A.~R.~Calderbank and P.~W.~Shor,
\emph{Good quantum error-correcting codes exist},
Phys.\ Rev.\ A \textbf{54} (1996), 1098--1105, \texttt{arXiv:quant-ph/9512032}, \texttt{doi:10.1103/PhysRevA.54.1098}.

\bibitem{Steane1996}
A.~Steane,
\emph{Multiple-particle interference and quantum error correction},
Proc.\ R.\ Soc.\ Lond.\ A \textbf{452} (1996), 2551--2577, \texttt{arXiv:quant-ph/9601029}, \texttt{doi:10.1098/rspa.1996.0136}.

\bibitem{KnillLaflamme1997}
E.~Knill and R.~Laflamme,
\emph{Theory of quantum error-correcting codes},
Phys.\ Rev.\ A \textbf{55} (1997), 900--911, \texttt{arXiv:quant-ph/9604034}, \texttt{doi:10.1103/PhysRevA.55.900}.

\bibitem{TillichZemor2014}
J.-P.~Tillich and G.~Z\'emor,
\emph{Quantum LDPC Codes With Positive Rate and Minimum Distance Proportional to the Square Root of the Blocklength},
IEEE Trans.\ Inf.\ Theory \textbf{60} (2014), 1193--1202, \texttt{arXiv:0903.0566}, \texttt{doi:10.1109/TIT.2013.2292061}.

\bibitem{BravyiTerhal2009}
S.~Bravyi and B.~Terhal,
\emph{A no-go theorem for a two-dimensional self-correcting quantum memory based on stabilizer codes},
New J.\ Phys.\ \textbf{11} (2009), 043029, \texttt{arXiv:0810.1983}, \texttt{doi:10.1088/1367-2630/11/4/043029}.

\bibitem{Bravyi2024Nature}
S.~Bravyi, A.~W.~Cross, J.~M.~Gambetta, D.~Maslov, P.~Rall, and T.~J.~Yoder,
\emph{High-threshold and low-overhead fault-tolerant quantum memory},
Nature \textbf{627} (2024), 778--782, \texttt{arXiv:2308.07915}, \texttt{doi:10.1038/s41586-024-07107-7}.

\bibitem{KovalevPryadko2013}
A.~A.~Kovalev and L.~P.~Pryadko,
\emph{Quantum Kronecker sum-product low-density parity-check codes with finite rate},
Phys.\ Rev.\ A \textbf{88} (2013), 012311, \texttt{arXiv:1212.6703}, \texttt{doi:10.1103/\allowbreak PhysRevA.88.012311}.

\bibitem{PanteleevKalachev2022}
P.~Panteleev and G.~Kalachev,
\emph{Asymptotically Good Quantum and Locally Testable Classical LDPC Codes},
Proc.\ 54th Annual ACM SIGACT Symp.\ Theory of Computing (STOC 2022), pp.~375--388, \texttt{arXiv:2111.03654}, \texttt{doi:10.1145/3519935.3520017}.

\bibitem{Harlow2017}
D.~Harlow,
\emph{The Ryu--Takayanagi Formula from Quantum Error Correction},
Commun.\ Math.\ Phys.\ \textbf{354} (2017), 865--912, \texttt{arXiv:1607.03901}, \texttt{doi:10.1007/s00220-017-2904-z}.

\bibitem{GrasslBethPellizzari1997}
M.~Grassl, Th.~Beth, and T.~Pellizzari,
\emph{Codes for the quantum erasure channel},
Phys.\ Rev.\ A \textbf{56} (1997), 33--38, \texttt{arXiv:quant-ph/9610042}, \texttt{doi:10.1103/PhysRevA.56.33}.

\bibitem{MacKayMitchisonMcFadden2004}
D.~J.~C.~MacKay, G.~Mitchison, and P.~L.~McFadden,
\emph{Sparse-Graph Codes for Quantum Error Correction},
IEEE Trans.\ Inf.\ Theory \textbf{50} (2004), 2315--2330, \texttt{arXiv:quant-ph/0304161}, \texttt{doi:10.1109/TIT.2004.834737}.

\bibitem{Ehatamm2026LeanQEC}
M.~Ehatamm, Y.~Lee, X.~Wu, and R.~Tao,
\emph{End-to-End Formalization of Quantum Error Correction},
\texttt{arXiv:2605.16523} (2026).

\bibitem{QECLean2026}
S.~Jain, N.~Raveendran, and A.~Albarghouthi,
\emph{QECLean: Formal Verification of Quantum Error-Correcting Codes in Lean~4},
\texttt{arXiv:2611.21236} (2026), \url{https://github.com/QECLean/QECLean}.

\bibitem{He2026QECert}
QECert Authors (He et~al.),
\emph{QECert: Formal Verification of Quantum Error-Correcting Codes in Lean~4},
\texttt{arXiv:2611.05047} (2026).

\bibitem{Jongsma2026StageIV}
E.~Jongsma,
\emph{Contracted Holographic Tensor Networks, Exact Harlow Quantum Error Correction, Non-Commuting JLMS, and the Perturbed Non-Commuting JLMS Gap Theorem in Lean~4},
Companion Stage~IV Lean~4 formalization (2026),
\url{https://github.com/dionyziuz/quantum-tensor-qec-palomar}.

\end{thebibliography}
\end{document}